\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\U}[2]{U[#1,#2]}
\newcommand{\E}[3]{E_{#1}[#2,#3]}
\newcommand{\PP}{\mathcal P}
\newcommand{\TT}{\mathcal T}
\newcommand{\kk}{\mathbb K}
\allowdisplaybreaks[2]
\title{Inclusions and invariant forms of Svinin's recurrences}
\author{Jason Turner}
\date{18 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Svinin's two adjacent-order inclusions hold at every order for
sequences with all entries nonzero. We give explicit coefficient
maps and disprove both inclusions at every order for unrestricted
polynomial solutions. We also prove Svinin's conjectured equivalence
of the associated recurrence and its invariant form for every
\(g\geq1\) on the nonzero-coordinate domain.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\section{Introduction}

The Somos--4 and Somos--5 equations are bilinear recurrences. Their
iterates are Laurent polynomials in the initial values, a property
that Fomin and Zelevinsky \cite[Theorem~1.8]{FZ} established for the two-term
Gale--Robinson family. Hone \cite[Proposition~2.3]{Hone} gave explicit
Somos--5 coefficients for a Somos--4 sequence in terms of its
conserved quantity. Svinin \cite[Theorem~5.1]{GR} subsequently showed that
Somos--4 sequences satisfy Gale--Robinson recurrences of each type
with suitable coefficients.

Hone, Roberts and Vanhaecke \cite[Section~4]{HRV} constructed a family of
integrable maps associated with the Volterra lattice and obtained
Somos--5 solutions from the genus-one map. Svinin \cite{Volterra}
used discrete polynomials to express the associated recurrences in
higher genus and exhibited the expression that later appeared in the
conjectured invariant form \cite[Section~5]{Volterra}. He then proved Laurentness for a family of odd-order
homogeneous recurrences and defined its even-order counterpart
\cite[Sections~5.3--5.4]{S1}. Tang \cite{Tang} established Laurentness
for the even orders. In Conjectures~5.2 and~5.3 of \cite{S1}, Svinin
asked whether each even-order sequence satisfies the next odd-order
recurrence and each odd-order sequence satisfies the next even-order
recurrence, in each case with suitable constant coefficients.

A second question concerns the recurrence in ratio coordinates.
Svinin \cite[Theorem~2.12]{S2} constructed its invariants and in
Conjecture~3.1 proposed an equivalent equation with those invariants
as coefficients. He verified the first two cases. In earlier work,
Svinin \cite[Section~5.3]{S0} derived the corresponding equation and
parameter formulas under a conjectured discrete-polynomial identity, since proved
in the \((1,1)\) specialization by the Trureturing project
\cite{Trureturing}. Section~\ref{sec:equiv} gives the precise
parameter correspondence. The earlier paper also established
solution-space inclusions for the recurrences in its \(S\)-polynomial
form \cite[Theorem~1]{S0}.

We prove both adjacent-order inclusions for nonzero sequences, with
explicit coefficient formulas. For unrestricted polynomial solutions
we give counterexamples at every order. We also prove the invariant
recurrence equivalence, with explicit recovery of the original
coefficients.

\section{Svinin's recurrences}

Work over a field \(\kk\). For a sequence \((t_n)_{n\in\mathbb Z}\)
with all entries nonzero, put
\begin{equation}\label{eq:uw}
w_n=\frac{t_nt_{n+2}}{t_{n+1}^2},\qquad
u_n=w_nw_{n+1}=\frac{t_nt_{n+3}}{t_{n+1}t_{n+2}}.
\end{equation}
For integers \(p,q\) and \(k\geq1\), let
\begin{equation}\label{eq:E}
\E{k}{p}{q}=
\sum_{\substack{p\leq i_1<\cdots<i_k\leq q\\i_{r+1}-i_r\geq2\ (1\leq r<k)}}
u_{i_1}\cdots u_{i_k}.
\end{equation}
The summation sets are the independent sets of size \(k\) in the path
on the integers from \(p\) to \(q\), with edges between successive
integers. Set \(E_0[p,q]=1\), also for an empty interval, and set \(E_k[p,q]=0\)
for \(k<0\) or when no admissible set exists. Write
\(\U{p}{q}=\prod_{i=p}^q u_i\), with an empty product equal to one. For \(p\leq q\), cancellation
in \eqref{eq:uw} gives
\begin{equation}\label{eq:Utel}
\U{p}{q}=\frac{t_p t_{q+3}}{t_{p+2}t_{q+1}}.
\end{equation}
We use the convention that an empty sum is zero.
For \(s,k\geq0\) and an integer \(n\), Svinin's polynomial
\(T_s^k(n)\) sums the monomials
\(\prod_{r=1}^k u_{n+\lambda_r+r-1}\) over
\(0\leq\lambda_1<\cdots<\lambda_k\leq s-1\), with \(T_s^0(n)=1\).
The substitution \(i_r=n+\lambda_r+r-1\) gives
\begin{equation}\label{eq:T-E}
T_s^k(n)=\E{k}{n}{n+s+k-2},\qquad
B_s^k(n)=T_s^k(n)\prod_{r=1}^{s+k}t_{n+r}.
\end{equation}
After substituting \eqref{eq:uw}, the denominator pairs
\(\{i_r+1,i_r+2\}\) in each monomial are disjoint and lie in
\(\{n+1,\ldots,n+s+k\}\). Cancelling them in the product defines
\(B_s^k(n)\) as a polynomial in the \(t_i\), including at zero coordinates.

Every recurrence below is imposed for all \(n\in\mathbb Z\).
For \(g\geq1\), \(N\in\{2g+2,2g+3\}\), and constants
\(a_0,\ldots,a_g\in\kk\), the polynomial equation \(R_N\) is
\begin{equation}\label{eq:polynomial-R}
\prod_{i=3}^{N-3}t_{n+i}
\bigl(t_nt_{n+N}-a_gt_{n+1}t_{n+N-1}-a_0t_{n+2}t_{n+N-2}\bigr)
=\sum_{j=1}^{g-1}a_j B_{N-j-3}^{j}(n+1).
\end{equation}
In the term with index \(j\),
\(B_{N-j-3}^j(n+1)=E_j[n+1,n+N-4]\prod_{i=2}^{N-2}t_{n+i}\).
Dividing by \(\prod_{i=3}^{N-3}t_{n+i}\) on nonzero sequences gives
\begin{equation}\label{eq:R}
t_nt_{n+N}=t_{n+2}t_{n+N-2}
\sum_{j=0}^{g-1}a_j\E{j}{n+1}{n+N-4}
+a_gt_{n+1}t_{n+N-1}.
\end{equation}
For \(N=2g+3\), divide by \(t_{n+2}t_{n+2g+1}\).
The left side is \(\U{n}{n+2g}\) by \eqref{eq:Utel}, and the ratio
multiplying \(a_g\) telescopes as
\[
\frac{t_{n+1}t_{n+2g+2}}{t_{n+2}t_{n+2g+1}}
=\prod_{\ell=1}^{g}u_{n+2\ell-1}.
\]
This is \(E_g[n+1,n+2g-1]\), since a path on \(2g-1\) vertices
has a unique independent set of size \(g\): its \(g-1\) gaps are
at least two, so they are all exactly two and the set includes both
ends. Thus the odd recurrence is
\begin{equation}\label{eq:odd}
\U{n}{n+2g}=\sum_{j=0}^g a_j\E{j}{n+1}{n+2g-1}.
\end{equation}

\section{The two inclusions}

\begin{theorem}\label{thm:inclusions}
Let \(g\geq1\) be an integer. Over any field, every \(R_{2g+2}\)
sequence with all entries nonzero satisfies \(R_{2g+3}\) with suitable
constant coefficients. Likewise, every \(R_{2g+3}\) sequence with all
entries nonzero satisfies \(R_{2g+4}\) with suitable constant
coefficients.

For every \(g\geq1\), both inclusions fail if the sequence classes
consist of all solutions of \eqref{eq:polynomial-R}, including those
with zero entries.
\end{theorem}

For \(p\leq q\) and \(k\geq1\), partitioning the independent sets
by whether they contain the indicated endpoint gives
\begin{align}
\E{k}{p}{q}&=\E{k}{p+1}{q}+u_p\E{k-1}{p+2}{q},\label{eq:left}\\
\E{k}{p}{q}&=\E{k}{p}{q-1}+u_q\E{k-1}{p}{q-2}.\label{eq:right}
\end{align}
They give the following identity for integers \(a<b\) and \(j\geq0\):
\begin{equation}\label{eq:endpoint}
u_a\E{j}{a+2}{b}-u_b\E{j}{a}{b-2}
=\E{j+1}{a}{b-1}-\E{j+1}{a+1}{b}.
\end{equation}
For \(b\geq a+2\), expanding the right side at \(a\) and \(b\)
cancels \(E_{j+1}[a+1,b-1]\) and leaves
\[
u_a E_j[a+2,b-1]-u_b E_j[a+1,b-2].
\]
For \(j\geq1\), expanding the left side at \(b\) and \(a\) gives
the same difference, since both expansions add the term
\(u_a u_b E_{j-1}[a+2,b-2]\). For \(j=0\), this term is zero
and the two expressions are both \(u_a-u_b\). For \(b=a+1\), the case \(j=0\) reads \(u_a-u_b=u_a-u_b\),
and all terms vanish for \(j\geq1\).

\begin{lemma}\label{thm:even}
Let \(g\geq1\), and suppose a nonzero sequence satisfies
\(R_{2g+2}\) with coefficients \(a_0,\ldots,a_g\). Then
\begin{equation}\label{eq:Ieven}
I^{\mathrm e}_n=\U{n}{n+2g}
+\sum_{j=0}^{g-1}a_j\E{j+1}{n+1}{n+2g-1}
\end{equation}
is independent of \(n\). The same sequence satisfies \(R_{2g+3}\) with
\begin{equation}\label{eq:beven}
b_0=I^{\mathrm e}_0,\qquad b_j=-a_{j-1}\quad(1\leq j\leq g).
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
K_n=\prod_{i=n}^{n+2g}w_i,\qquad
v_n=\prod_{i=n+1}^{n+2g-1}w_i,\qquad
A_n=\sum_{j=0}^{g-1}a_j\E{j}{n+1}{n+2g-2}.
\]
The even recurrence is exactly
\begin{equation}\label{eq:evenK}
K_n=a_g+\frac{A_n}{v_n}.
\end{equation}
Indeed, pairing \(w_iw_{i+1}=u_i\) gives \(K_nv_n=\U{n}{n+2g-1}
=t_nt_{n+2g+2}/(t_{n+2}t_{n+2g})\) and
\(v_n=t_{n+1}t_{n+2g+1}/(t_{n+2}t_{n+2g})\), so this follows
directly from \eqref{eq:R}. Since \(K_nK_{n+1}=\U{n}{n+2g}\),
\begin{align*}
\U{n+1}{n+2g+1}-\U{n}{n+2g}
&=K_{n+1}(K_{n+2}-K_n)\\
&=u_{n+1}A_{n+2}-u_{n+2g}A_n\\
&=\sum_{j=0}^{g-1}a_j
\bigl(\E{j+1}{n+1}{n+2g-1}-\E{j+1}{n+2}{n+2g}\bigr).
\end{align*}
In the second line we used
\(K_{n+1}/v_{n+2}=u_{n+1}\) and
\(K_{n+1}/v_n=u_{n+2g}\); the last line is \eqref{eq:endpoint}.
This is \(I^{\mathrm e}_{n+1}=I^{\mathrm e}_n\). Rearranging
\eqref{eq:Ieven} gives \eqref{eq:odd} with the coefficients
\eqref{eq:beven}.
\end{proof}

\begin{lemma}\label{thm:odd}
Let \(g\geq1\), and suppose a nonzero sequence satisfies
\(R_{2g+3}\) with coefficients \(a_0,\ldots,a_g\). Then
\begin{equation}\label{eq:Iodd}
I^{\mathrm o}_n=\U{n}{n+2g+1}
+\sum_{j=0}^{g-1}a_j\E{j+1}{n+1}{n+2g}
\end{equation}
is independent of \(n\). The same sequence satisfies \(R_{2g+4}\) with
\begin{equation}\label{eq:bodd}
b_0=I^{\mathrm o}_0,\qquad b_j=-a_{j-1}\quad(1\leq j\leq g),
\qquad b_{g+1}=0.
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{eq:odd} at \(n+2\) and at \(n\). Identity
\eqref{eq:endpoint} gives
\begin{align*}
\U{n+1}{n+2g+2}-\U{n}{n+2g+1}
&=u_{n+1}\U{n+2}{n+2g+2}-u_{n+2g+1}\U{n}{n+2g}\\
&=\sum_{j=0}^{g}a_j
\bigl(\E{j+1}{n+1}{n+2g}-\E{j+1}{n+2}{n+2g+1}\bigr).
\end{align*}
Each path in the last line consists of \(g\) adjacent pairs,
with at most one vertex from each pair in an independent set.
The term with \(j=g\) is therefore zero.
The remaining identity states that \(I^{\mathrm o}_n\) is constant.
Thus
\[
\U{n}{n+2g+1}=\sum_{j=0}^{g}b_j\E{j}{n+1}{n+2g}.
\]
Multiplying by \(t_{n+2}t_{n+2g+2}\), and using
\(\U{n}{n+2g+1}=t_nt_{n+2g+4}/(t_{n+2}t_{n+2g+2})\),
gives \eqref{eq:R} for \(N=2g+4\), with genus parameter \(g+1\) and \(b_{g+1}=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inclusions}]
Lemmas~\ref{thm:even} and \ref{thm:odd} give the inclusions on nonzero
sequences.

For the polynomial inclusions, fix a target order \(M\geq5\).
Set \(t_i=1\) for \(i=0,M\) and for \(3\leq i\leq M-3\), and set
\(t_i=0\) elsewhere. Take all coefficients of \(R_{M-1}\) equal to
zero. There is no pair of supported indices at distance \(M-1\):
within \([0,M]\) the only possible pairs are \((0,M-1)\) and
\((1,M)\). Thus \(t_nt_{n+M-1}=0\) for every \(n\), and
\eqref{eq:polynomial-R} holds for the source order.

For \(R_M\) at \(n=0\), the leading product
\(t_0 t_M\prod_{i=3}^{M-3}t_i\) is \(1\). The terms involving
\(t_1t_{M-1}\) and \(t_2t_{M-2}\) vanish. Each monomial of the
remaining terms is formed from \(\prod_{i=2}^{M-2}t_i\) by
substituting the ratios in \eqref{eq:uw} at an independent set in
\([1,M-4]\) and cancelling denominators. If the set omits \(1\),
the product's factor \(t_2\) remains. If it contains \(1\), the
numerator of \(u_1\) contributes \(t_1\), which no denominator
contains. Thus all the remaining terms vanish for any target
coefficients. Taking \(M=2g+3\) and \(M=2g+4\) gives the two
counterexamples for each \(g\geq1\).
\end{proof}

\section{A path convolution identity}\label{sec:convolution}

For integers \(a\), \(s\geq1\), and \(k\geq0\), define Svinin's second polynomial family
\begin{equation}\label{eq:S}
S_s^k(a)=\sum_{0\leq\lambda_1\leq\cdots\leq\lambda_k\leq s-1}
\prod_{j=1}^k u_{a+\lambda_j+k-j},\qquad S_s^0(a)=1.
\end{equation}
Throughout this section and the next, the variables \(u_i\) may be taken
as independent. The identities may be specialized to any field with
all displayed denominators nonzero.

\begin{lemma}\label{lem:convolution}
For every \(h\geq0\) and every integer \(a\),
\begin{equation}\label{eq:convolution}
\sum_{s=0}^{h}(-1)^s
S_{h-s+2}^{h-s}(a+s)\E{s}{a}{a+2h-1}=\U{a+h+1}{a+2h}.
\end{equation}
This is a polynomial identity over the integers.
\end{lemma}

\begin{proof}
For \(h=0\), both sides equal one. Suppose \(h\geq1\), and put
\(c=a+h\). Let \(J\) be the matrix over \(\mathbb Z[u_a,\ldots,u_{a+2h-1}]\)
on vertices
\(a,a+1,\ldots,a+2h\) with entries
\(J_{i,i+1}=1\) and \(J_{i+1,i}=u_i\) for \(a\leq i<a+2h\),
with all other entries zero.
Writing \(I\) for the identity matrix and \(z\) for an indeterminate, we have
\begin{equation}\label{eq:char}
\det(zI-J)=\sum_{s=0}^{h}(-1)^s \E{s}{a}{a+2h-1}z^{2h+1-2s}.
\end{equation}
In the determinant expansion, the nonzero permutations have only
fixed points and adjacent transpositions, since a longer cycle in the permutation would give a cycle in the
undirected path. Each selected adjacent transposition contributes \(-u_i\); the
selected edges must be pairwise nonadjacent.

For \(d\geq0\) and vertices \(i,j\), the entry \((J^d)_{i,j}\) is the sum of the weights of length-\(d\)
walks from \(i\) to \(j\) in the finite path, by matrix multiplication.
The weight of a walk is the product of its step weights. Consider
walks on the unrestricted integer line, with weight one
for a right step and weight \(u_i\) for the left step from \(i+1\)
to \(i\). A walk of length \(2k+1\) from \(c\) to \(c+1\)
with \(k\geq0\) has \(k\) left steps and \(k+1\) right steps. For \(1\leq j\leq k\), if \(\lambda_j\)
counts the right steps before its \(j\)-th left step, then
\(0\leq\lambda_1\leq\cdots\leq\lambda_k\leq k+1\), and the
left-step weight is \(u_{c+\lambda_j-j}\). For \(k>0\), insert
\(\lambda_1\) right steps before the first left step,
\(\lambda_{j+1}-\lambda_j\) between left steps \(j\) and \(j+1\),
and \(k+1-\lambda_k\) after the last. For \(k=0\) the walk is one
right step. Thus the total unrestricted weight is \(S_{k+2}^k(c-k)\).

If \(k<h\), every such walk stays in the finite interval. Leaving to
the left requires \(h+1\) steps to reach \(a-1\) and \(h+2\) more
to reach \(c+1\). Leaving to the right requires \(h+1\) steps to
reach \(a+2h+1\) and \(h\) more to reach \(c+1\).
For \(k=h\), exactly one walk leaves: \(h+1\) right steps followed
by \(h\) left steps. Its weight is \(\U{a+h+1}{a+2h}\).
Thus
\[
S_{h+2}^h(a)=(J^{2h+1})_{c,c+1}+\U{a+h+1}{a+2h},
\]
and, for \(1\leq s\leq h\),
\[
S_{h-s+2}^{h-s}(a+s)=(J^{2h+1-2s})_{c,c+1}.
\]
Taking the \((c,c+1)\) entry of the Cayley--Hamilton identity
associated with \eqref{eq:char} proves \eqref{eq:convolution}.
\end{proof}

\section{The invariant recurrence}\label{sec:equiv}

Fix an integer \(g\geq1\), a sequence \((u_n)_{n\in\mathbb Z}\) of
nonzero elements of \(\kk\), and coefficients \(\alpha_0,\ldots,\alpha_g\in\kk\).
The associated recurrence of \cite[Equation~(0.6)]{S2} is
\begin{equation}\label{eq:associated}
\U{n}{n+2g}=\sum_{j=0}^g\alpha_jT_{2g-j}^j(n+1).
\end{equation}
To reproduce exactly the invariants of \cite[Theorem~2.12]{S2},
define, at the indices used below,
\[
P_s^k(a)=T_s^k(a)-u_au_{a+s+k-2}T_{s-2}^{k-2}(a+2)
\quad(k\geq2,\ s\geq k+1),
\]
with \(P_s^0(a)=1\) and \(P_s^1(a)=T_s^1(a)\). For \(0\leq r\leq g\)
and \(a\in\mathbb Z\), put
\begin{align}
\PP_r(a)&=\sum_{q=0}^{g-r}\alpha_{r+q}P_{2g-2r-q+1}^q(a),\label{eq:Pr}\\
\TT_r(a)&=\sum_{q=0}^{g-r}\alpha_{r+q}T_{2g-2r-q}^q(a).\label{eq:Tr}
\end{align}
For the window \(u_0,\ldots,u_{2g-1}\), set \(H_0=1\) and
\begin{equation}\label{eq:Hs}
H_s=T_{2g-s+1}^s(0)
+\sum_{r=0}^{s-1}T_{2g-s-r}^{s-r-1}(r+1)
\frac{\PP_r(r)}{\U{r}{2g-r-1}},\qquad 1\leq s\leq g.
\end{equation}
These are the functions in \cite[Equation~(2.22)]{S2}. Write \(H_s(n)\)
for the same function with each coordinate index shifted by \(n\),
and put
\[
C_r(n)=\frac{\PP_r(n+r)}{\U{n+r}{n+2g-r-1}},
\qquad 0\leq r<g .
\]

\begin{lemma}\label{thm:residual}
For every \(g\geq1\), the following identity holds in the Laurent
polynomial ring in independent variables \(u_0,\ldots,u_{2g}\)
over \(\mathbb Z[\alpha_0,\ldots,\alpha_g]\).
\begin{equation}\label{eq:residual}
u_g\sum_{s=0}^g(-1)^sS_{g-s+2}^{g-s}(s)H_s-(-1)^g\alpha_g
=\frac{\U{0}{2g}-\TT_0(1)}{\U{0}{g-1}}.
\end{equation}
\end{lemma}

\begin{proof}
Using \eqref{eq:T-E} on each \(T\) in \eqref{eq:Hs} gives
\begin{equation}\label{eq:Htri}
H_s=\E{s}{0}{2g-1}+\sum_{r=0}^{s-1}\E{s-r-1}{r+1}{2g-r-2}C_r(0).
\end{equation}
Let \(F=\sum_{s=0}^g(-1)^sS_{g-s+2}^{g-s}(s)H_s\).
For the free term of \eqref{eq:Htri}, apply
Lemma~\ref{lem:convolution} with \((h,a)=(g,0)\). In the coefficient
of \(C_r(0)\), set \(s=r+1+j\), where \(0\leq j\leq g-r-1\).
After taking out \((-1)^{r+1}\), the sum is the convolution with
\((h,a)=(g-r-1,r+1)\). Thus
\begin{align}
F&=\U{g+1}{2g}
+\sum_{r=0}^{g-1}(-1)^{r+1}C_r(0)\U{g+1}{2g-r-1}\notag\\
&=\U{g+1}{2g}
+\sum_{r=0}^{g-1}(-1)^{r+1}\frac{\PP_r(r)}{\U{r}{g}}.\label{eq:F}
\end{align}
For \(v\geq k+1\) and \(k\geq0\), the endpoint decompositions are
\begin{align}
P_v^k(x)&=T_{v-1}^k(x+1)+u_xT_{v-2}^{k-1}(x+2)\notag\\
&=T_{v-1}^k(x)+u_{x+v+k-2}T_{v-2}^{k-1}(x+1),\label{eq:Pends}
\end{align}
Terms of negative degree are omitted. The two expansions partition
the independent sets according to the left or right endpoint, with
simultaneous selection of both endpoints excluded.
Sum the first expansion with the coefficients in \eqref{eq:Pr},
replacing \(q\) by \(q-1\) as the summation index in the second
contribution. This gives
\begin{equation}\label{eq:Ptelescope}
\PP_r(r)=\TT_r(r+1)+u_r\TT_{r+1}(r+2)
\quad(0\leq r<g),\qquad \TT_g(a)=\alpha_g\quad(a\in\mathbb Z).
\end{equation}
Multiplication of \eqref{eq:F} by \(\U{0}{g}\) now gives the
telescoping sum
\begin{align*}
\U{0}{g}F
&=\U{0}{2g}+\sum_{r=0}^{g-1}(-1)^{r+1}\U{0}{r-1}\PP_r(r)\\
&=\U{0}{2g}-\TT_0(1)+(-1)^g\U{0}{g-1}\alpha_g.
\end{align*}
For \(0\leq r<g-1\), the term containing \(u_r\TT_{r+1}(r+2)\)
from \(\PP_r(r)\) cancels the term containing \(\TT_{r+1}(r+2)\)
from \(\PP_{r+1}(r+1)\). Division by \(\U{0}{g-1}\) proves \eqref{eq:residual}.
\end{proof}

\subsection*{Invariance of the coefficients}

Set \(A_s(n)=T_{2g-s+1}^{s}(n)\) for \(1\leq s\leq g\).

\begin{lemma}\label{lem:invariance}
For \(1\leq s\leq g\), the following identity holds in the Laurent polynomial ring in
\(u_n,\ldots,u_{n+2g}\) over \(\mathbb Z[\alpha_0,\ldots,\alpha_g]\).
\begin{equation}\label{eq:invariance}
H_s(n+1)-H_s(n)
=\bigl(A_s(n+1)-A_s(n)\bigr)
\left(1-\frac{\TT_0(n+1)}{\U{n}{n+2g}}\right).
\end{equation}
In particular, \eqref{eq:associated} preserves every \(H_s\).
\end{lemma}

\begin{proof}
For \(v\geq k\geq1\), subtracting the endpoint decompositions on
the intervals shifted by one gives
\begin{equation}\label{eq:Tdiff}
T_v^k(x)-T_v^k(x+1)
=u_xT_{v-1}^{k-1}(x+2)
-u_{x+v+k-1}T_{v-1}^{k-1}(x+1).
\end{equation}
For \(0\leq m\leq g\), put
\[
L_m(n)=\frac{\TT_{g-m}(n+1)}{\U{n}{n+2m}}.
\]
Thus \(L_0(n)=\alpha_g/u_n\). Applying \eqref{eq:Tdiff} to the
terms of positive degree in \(\TT_r(x)-\TT_r(x+1)\) gives
\[
\TT_r(x)-\TT_r(x+1)
=u_x\TT_{r+1}(x+2)-u_{x+2g-2r-1}\TT_{r+1}(x+1)
\quad(0\leq r<g).
\]
With \(r=g-m\) and \(x=n+1\), divide by
\(\U{n+1}{n+2m}\), for \(1\leq m\leq g\), and rearrange to obtain
\begin{equation}\label{eq:Ldiff}
L_{m-1}(n+2)-L_{m-1}(n+1)
=u_nL_m(n)-u_{n+2m+1}L_m(n+1).
\end{equation}
For \(0\leq s\leq m\leq g\), define
\[
J_{m,s}(n)=\sum_{q=0}^sP_{2m-s-q+2}^{s-q}(n+q)L_{m-q}(n+q).
\]
We claim that
\begin{equation}\label{eq:Jdiff}
J_{m,s}(n+1)-J_{m,s}(n)
=T_{2m-s+1}^s(n+1)\bigl(L_m(n+1)-L_m(n)\bigr).
\end{equation}
For \(s=0\) this is \(J_{m,0}=L_m\). For the induction step,
separate the \(q=0\) term to obtain
\[
J_{m,s}(n)=P_{2m-s+2}^s(n)L_m(n)+J_{m-1,s-1}(n+1).
\]
By the induction hypothesis at \(n+1\) and \eqref{eq:Ldiff},
the difference is
\begin{align*}
&\bigl(P_{2m-s+2}^s(n+1)-u_{n+2m+1}T_{2m-s}^{s-1}(n+2)\bigr)L_m(n+1)\\
&\qquad-\bigl(P_{2m-s+2}^s(n)-u_nT_{2m-s}^{s-1}(n+2)\bigr)L_m(n).
\end{align*}
The right and left endpoint expansions in \eqref{eq:Pends},
respectively, reduce both coefficients to \(T_{2m-s+1}^s(n+1)\). This proves \eqref{eq:Jdiff}, including
the boundary \(m=s\), where the induction ends at \(J_{0,0}=L_0\).

The first identity in \eqref{eq:Pends} gives
\[
C_r(n)=u_{n+2g-r}L_{g-r}(n+r)+L_{g-r-1}(n+r+1).
\]
Substitute this into the \(n\)-shift of \eqref{eq:Hs} and collect the coefficient of
\(L_{g-q}(n+q)\). For \(1\leq q<s\), that coefficient is
\[
T_{2g-s-q+1}^{s-q}(n+q)
+u_{n+2g-q}T_{2g-s-q}^{s-q-1}(n+q+1)
=P_{2g-s-q+2}^{s-q}(n+q).
\]
For \(q=s\) it is one. For \(q=0\) it is
\(u_{n+2g}T_{2g-s}^{s-1}(n+1)=P_{2g-s+2}^s(n)-A_s(n)\).
Hence
\begin{equation}\label{eq:HJ}
H_s(n)=J_{g,s}(n)+A_s(n)\bigl(1-L_g(n)\bigr).
\end{equation}
Take the difference and use \eqref{eq:Jdiff}. The terms involving
\(L_g(n+1)\) cancel, leaving
\[
H_s(n+1)-H_s(n)
=\bigl(A_s(n+1)-A_s(n)\bigr)\bigl(1-L_g(n)\bigr).
\]
This is \eqref{eq:invariance}, since \(L_g(n)=\TT_0(n+1)/\U{n}{n+2g}\).
\end{proof}

\begin{theorem}\label{thm:equiv}
For every integer \(g\geq1\), on sequences with all \(u_n\) nonzero,
the associated recurrence \eqref{eq:associated} is equivalent to
\begin{equation}\label{eq:Srec}
u_{n+g}\sum_{s=0}^g(-1)^sS_{g-s+2}^{g-s}(n+s)H_s
=(-1)^g\alpha_g,\qquad H_0=1,
\end{equation}
where \(H_1,\ldots,H_g\in\kk\) are constant. For a fixed nonzero
initial window, the parameters
\((\alpha_0,\ldots,\alpha_{g-1};\alpha_g)\) and
\((H_1,\ldots,H_g;\alpha_g)\) correspond by an invertible triangular
change given by evaluating \eqref{eq:Hs} at that window.
\end{theorem}

\begin{proof}
The forward implication follows from Lemma~\ref{thm:residual}
and Lemma~\ref{lem:invariance}. For the reverse implication, fix
\(u_0,\ldots,u_{2g-1}\), all nonzero, and prescribe
\(H_1,\ldots,H_g,\alpha_g\). Recover \(C_r(0)\) successively by
\begin{equation}\label{eq:Cinverse}
C_r(0)=H_{r+1}-\E{r+1}{0}{2g-1}
-\sum_{j=0}^{r-1}\E{r-j}{j+1}{2g-j-2}C_j(0)
\quad(0\leq r<g).
\end{equation}
Next recover \(\alpha_{g-1},\ldots,\alpha_0\), in that order, by
\begin{equation}\label{eq:ainverse}
\alpha_r=\U{r}{2g-r-1}C_r(0)
-\sum_{q=1}^{g-r}\alpha_{r+q}P_{2g-2r-q+1}^q(r)\quad(0\leq r<g).
\end{equation}
These formulas solve \eqref{eq:Htri} and \eqref{eq:Pr} exactly.
Apply this inversion at each window
\(u_n,\ldots,u_{n+2g-1}\) of a nonzero sequence satisfying
\eqref{eq:Srec}. With the coefficients recovered at that window,
the residual identity gives \eqref{eq:associated} at \(n\).
Lemma~\ref{lem:invariance}, applied to this step with those
coefficients held fixed, gives the same prescribed values of
\(H_1,\ldots,H_g\) at the next window. Uniqueness of the
triangular inversion there implies the recovered coefficients agree at
consecutive windows. They are therefore constant, and the sequence
satisfies \eqref{eq:associated} with those coefficients.
\end{proof}

\subsection*{Comparison with Svinin's earlier formulas}

In \cite[Equations~(87)--(90)]{S0}, take the
indices \(k=g\), \(s=g+1\), and \(i=n\), and its coefficients
\(c_j=\alpha_{g-j}/\alpha_g\) for \(1\leq j\leq g\) and \(\alpha_g\ne0\).
On \eqref{eq:associated}, the denominator in its equation~(89)
is \(\U{n}{n+2g}/\alpha_g\), and the numerator polynomial is
\(\TT_r(n+r+1)/\alpha_g\). The two end products cancel the first
and last \(r\) factors, giving \(L_{g-r}(n+r)\). Reindexing its
equation~(90) by \(q=r-j\) gives \(J_{g,r}(n)\), which equals
\(H_r(n)\) by \eqref{eq:HJ} on the recurrence. Its equation~(87)
then reduces to \eqref{eq:Srec}, since the two products on its
right multiply to \(\U{n}{n+2g}/u_{n+g}\).

The forward equation also follows at \(\alpha_g=0\) by specializing
the resulting algebraic identity. Indeed, over \(\mathbb Z\), impose
\eqref{eq:associated} at \(n=0\) in the Laurent polynomial ring in
\(u_0,\ldots,u_{2g}\) with polynomial parameters
\(\alpha_0,\ldots,\alpha_g\). The relation eliminates \(\alpha_0\)
with coefficient \(1\) on the right side, leaving a Laurent
polynomial domain in the coordinates with independent parameters
\(\alpha_1,\ldots,\alpha_g\). The difference of the two sides of
\eqref{eq:Srec}, with \(H_s\) given by \eqref{eq:Hs}, lies in this
domain and vanishes in its fraction field by the preceding
comparison. It therefore vanishes under every specialization
with nonzero coordinates.

\end{document}